\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,microtype,graphicx,hyperref}
\hypersetup{hidelinks,pdftitle={How little low-frequency power can a finitely dependent sign field have?},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb Z}\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}\newcommand{\Prob}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\hb}{h_{\mathrm b}}
\title{How little low-frequency power can a\\ finitely dependent sign field have?}
\author{Mark Gladden - Astra 6.2\\\small EQP.ai research laboratory}
\date{}
\begin{document}\maketitle
\begin{abstract}
For a balanced stationary sign field on the integer lattice, consider the fraction of covariance power in a fixed ball around frequency zero. Among fields for which collections of sites separated by distance at least \(L\) are independent, the smallest possible fraction is of order \(L^{-d}\) in dimension \(d\). The lower bound follows by predicting one spin from a remote boundary using a recurrence that fails only at sparse sites. A finite-window construction with independent priorities and signs attains the order. It converges on finite sets to a random checkerboard, yet its stationary Hamming distance from every sign law with a spectral gap is exactly one half. A separate model with geometric rectangular grains attains the same exponent for a two-sided exponential remote-dependence envelope without being finitely dependent. For bounded integer fields the local recurrence also gives a Shannon entropy bound of order \(\epsilon\log(1/\epsilon)\) in the leakage \(\epsilon\), attained in order on a fixed four-value alphabet with nonvanishing variance.
\end{abstract}

\section{The leakage problem}
A checkerboard with a random overall sign has its entire power at the corner of the frequency torus. Far-apart spins determine each other. At the other extreme, independent fair signs have a flat spectrum. How much power near frequency zero must remain if a field is allowed to coordinate its signs over distances smaller than \(L\), but no farther?

Write \(\T^d=(-\pi,\pi]^d\), with normalized Haar measure \(m_d\), and let \(B_\kappa\) be the open intrinsic Euclidean ball of radius \(0<\kappa<\pi\) centered at zero. Fix \(d\ge1\). Stationarity below means invariance of the joint law under all lattice translations. For a square-integrable stationary real field \(X\) on \(\Z^d\), let \(\mu_X\) denote its covariance spectral measure, so \(\operatorname{Cov}(X_0,X_h)=\int e^{ih\cdot q}\dd\mu_X(q)\). Its second-moment spectral measure is \(\nu_X=\mu_X+|\E X_0|^2\delta_0\). Set \(\epsilon(X)=\mu_X(B_\kappa)\). For an integer \(L\ge1\), call a field \emph{\(L\)-dependent} if any two sets of sites at \(\ell^\infty\)-distance at least \(L\) generate independent sigma fields. In the strict-inequality convention this is \((L-1)\)-dependence. Write \(\mathcal F_L\) for the stationary \(L\)-dependent, \(\{-1,1\}\)-valued fields with \(\Prob(X_0=1)=1/2\). They have unit variance. Vanishing covariance beyond a fixed range alone does not imply this independence. Although the matching example is a block factor, the lower bound does not assume a block representation; these classes can differ \cite{holroyd}.

\begin{theorem}\label{th:main}
There are positive finite constants \(c_{d,\kappa},C_{d,\kappa}\), independent of \(L\), such that
\[
 c_{d,\kappa}L^{-d}\ \le\ \inf_{X\in\mathcal F_L}\epsilon(X)
 \ \le\ C_{d,\kappa}L^{-d}.
\]
The upper bound is attained in order by a translation-equivariant factor of independent site labels using only one box of side \(L\). No optimal constant or optimal law is asserted.
\end{theorem}

There are two obstructions to confusing this limit with an exact spectral gap. First, an integer local equation, valid for exact gaps, has few violations when leakage is small. Nevertheless, the independent boundary must fail to predict the center spin at least half of the time. A box of order \(L^d\) equations thus contains a violation with positive probability, yielding the lower bound. Second, despite its few local defects, even an optimally scaled approximant need not admit a global repair with few spin changes. Section~\ref{sec:repair} separates stationary Hamming distance from convergence on individual fixed windows.

For finitely valued stationary sequences, an actual spectral hole implies periodicity in one dimension \cite{bsw}. For higher-dimensional uniformly discrete fields, a periodicity theorem of Lachièze-Rey assumes that the spectral support lies in a simply connected subset of the torus \cite[Theorem 7]{rigid}; an arbitrary open hole need not provide that hypothesis. The reference result in two dimensions \cite{comp} concerns integer filters annihilating exactly gapped fields; it does not give an error estimate for a width-optimal filter when the gap has positive mass. We use only the small-polynomial mechanism, not the classification of optimal filters. Only the dimension lift and the modification for a hole away from zero are needed here; they are recorded in Appendix~\ref{app:bridge}. The discrete entropy bound below also differs from the differential-entropy degeneracy obtained under joint-density assumptions in \cite{agl}. The elementary priority collision probability in our construction is the classical intersection-over-union probability from MinHash \cite{broder}; see also \cite[\S5.2]{min}; the quantitative spectral bounds concern the parity-marked field, not the collision rule itself.

\section{What a small leak implies locally}\label{sec:local}
For a finite Laurent polynomial \(R(z)=\sum_w a_w z^w\) put \((R(T)X)_v=\sum_w a_w X_{v+w}\). This operation is on the original samples, not on their possibly noninteger centering.

\begin{lemma}\label{lm:defect}
Fix \(M<\infty\). There is a nonzero integer polynomial \(R\) and \(K<\infty\), depending only on \(d,\kappa,M\), such that every stationary integer field with \(|X_v|\le M\) almost surely has
\[
 p_R:=\Prob\big((R(T)X)_0\ne0\big)\le K\,\epsilon(X).
\]
\end{lemma}
\begin{proof}
By Appendix~\ref{app:bridge} there is an integer polynomial \(H\ne0\) that vanishes at the constant mode and has modulus \(<1/2\) outside a closed box strictly inside \(B_\kappa\). Take a smooth cutoff \(\theta\) equal to one off \(B_\kappa\), supported where \(|H|\le\rho<1\), and zero in a neighborhood of the box. The Fourier coefficient norm \(\|g\|_W=\sum_v|\widehat g(v)|\) is bounded by a constant times the Sobolev norm \(H^s\) for integer \(s>d/2\). The product rule gives \(\|\theta H^j\|_W\le C(1+j)^s\rho^{j-s}\) for \(j\ge s\), because differentiation hits at most \(s\) of the factors. Choose \(j\) so \(M\|\theta H^j\|_W<1/2\), and set \(R=H^j\). In \(R(T)X=(\theta R)(T)X+((1-\theta)R)(T)X\) the first term has modulus \(<1/2\) samplewise. The second has second moment at most \(\|(1-\theta)R\|_\infty^2\epsilon(X)\) by spectral isometry: its multiplier is zero off the ball and at the mean atom. A nonzero integer residual forces this term to have modulus greater than \(1/2\). Markov's inequality proves the claim with \(K=4\|(1-\theta)R\|_\infty^2\). A small second moment by itself would not remove the contribution from frequencies outside the ball.
\end{proof}

\begin{lemma}\label{lm:boundary}
For a stationary finitely valued \(L\)-dependent field with largest one-site atom at most \(1-\eta\), every nonzero finite real Laurent polynomial \(A\) satisfies
\[
 \Prob((A(T)X)_0\ne0)\ \ge\ \eta/(2L-1)^d .
\]
\end{lemma}
\begin{proof}
Choose an integer linear functional that takes distinct values on the support of \(A\), for example by avoiding its finitely many hyperplanes of ties. Translate the support so that its unique maximal exponent is \(0\). This does not affect the residual probability. The equation with pivot \(v\) expresses \(X_v\) using only lower sites when its residual vanishes. Let \(I=\{1-L,\ldots,L-1\}^d\). If \(r\) bounds the radii of all translated exponents, set \(D=((I+[-r,r]^d)\cap\Z^d)\setminus I\). This entire boundary is at distance at least \(L\) from the origin. From its observed values, solve the zero-residual equations in \(I\) in increasing height order; ties between sites can be ordered arbitrarily. Boundary predecessors are known and the pivot coefficient is nonzero. This predicts a real value for \(X_0\), correctly whenever every one of the \(|I|\) actual equations has zero residual. Independence makes the predictor's success probability at most \(1-\eta\), even if it outputs a nonalphabet value. The union bound and stationarity now give \(\eta\le |I|p_A\). This argument allows a large recurrence radius because it costs boundary thickness but no additional pivot sites.
\end{proof}

In Theorem~\ref{th:main}, \(\eta=1/2\). Applying the two lemmas with \(M=1\) gives the explicit lower bound \(1/[2K(2L-1)^d]\). Both discreteness and independence matter. For example, normalize the Gaussian moving average \((1-T_1)^m W\) of iid standard Gaussians to variance one. Its covariance density is \(|1-e^{iq_1}|^{2m}/\binom{2m}{m}\); its dependence range is \(m+1\). The central binomial coefficient is at least \(4^m/(2m+1)\), so its leakage is at most \((2m+1)\sin^{2m}(\kappa/2)\). A continuous alphabet can evade the lower bound even with finite dependence and unit variance.

\section{A finite-window field attaining the exponent}\label{sec:block}
Write \(Q_L=\{0,\ldots,L-1\}^d\). At site \(v\) put an independent uniform priority \(U_v\) and an independent fair sign \(\sigma_v\). Denote the unique site of least priority in \(n+Q_L\) by \(a(n)\). Define
\[
 X^{(L)}_n=(-1)^{\sum_j(n_j-a(n)_j)}\,\sigma_{a(n)}.
\]
Priorities are continuous, so ties have probability zero simultaneously in the countable family of windows. The parity is relative to the selected site, making the rule translation-equivariant without a common random phase. Separated collections of windows use disjoint sets of iid inputs, proving the required sigma-field independence.

Figure~\ref{fig:windows} shows why the parity of the displacement matters even when both boxes select the same site.
\begin{figure}[htbp]
\centering
\includegraphics[width=.84\linewidth]{figures/window-overlap.pdf}
\caption{Two side-two windows on the square lattice. Solid and dashed outlines mark the windows; diamonds mark shared sites, open circles the others. With continuous iid priorities, the least-priority site of the union is uniformly distributed, so the chance of a common winner is the fraction of shared sites. Its mark contributes with opposite signs across the edge shift (A) and with equal signs across the diagonal shift (B). Different winners contribute zero in expectation.}
\label{fig:windows}
\end{figure}

Put \(k(h)=\prod_{j=1}^d(L-|h_j|)_+\) and \(V=L^d\). Two windows have the same winner if and only if the least priority of their union is in their intersection. Different winners give independent centered marks. Hence
\begin{equation}\label{eq:cov}
 \E X^{(L)}_0 X^{(L)}_h=(-1)^{\sum_j h_j}\frac{k(h)}{2V-k(h)}.
\end{equation}
Its covariance density \(f_L\) is a trigonometric polynomial of mass one, and cannot vanish on any nonempty open set. For adjacent sites the probability of equal signs is \(1/(L+1)\). This alone gives an \(O(L^{-1})\) bound via the multiplier \(1+e^{iq_j}\), which misses the higher-dimensional scale.

Set \(t(a)=(1-|a|/L)_+\) for \(a\in\Z\), and \(g_m(\theta)=\sum_a t(a)^m e^{-ia\theta}\). The triangle sequence \(t\) is positive definite, being the normalized overlap of two translated intervals. Its integer powers are positive definite as well, so \(g_m\ge0\). Expanding \(u/(2-u)\) at \(u=k(h)/V\) gives
\[
 f_L(q)=\sum_{m\ge1}2^{-m}\prod_{j=1}^d g_m(q_j-\pi).
\]
All series are uniformly convergent for fixed \(L\), since \(|g_m|\le 2L-1\). The even sequence \(b_a=t(a)^m\) is convex on the nonnegative integers. All its second differences are nonnegative except at zero, whose value is \(-2[1-(1-1/L)^m]\). They sum to zero. Taking the absolute values of their Fourier sum gives
\[
 0\le g_m(\theta)\le
 \frac{1-(1-1/L)^m}{\sin^2(\theta/2)}
 \le \frac{m}{L\sin^2(\theta/2)}\qquad(\theta\notin2\pi\Z).
\]
On the ball, each denominator after the shift is at least \(\cos^2(\kappa/2)\). With \(M_d=\sum_{m\ge1}2^{-m}m^d\) this proves
\begin{equation}\label{eq:upper}
 \epsilon(X^{(L)})\le m_d(B_\kappa) M_d
             \cos^{-2d}(\kappa/2)L^{-d}.
\end{equation}
This finishes Theorem~\ref{th:main}. One can check the order for this construction without the universal lower bound. The first summand alone is a product of Fej\'er kernels with weight \(1/2\). Integrating over the inscribed cube \([-a,a]^d,\ a=\kappa/\sqrt d\), and bounding the denominators in \(\frac1L\sin^2(L\theta/2)/\sin^2(\theta/2)\) by one gives
\[
 \epsilon(X^{(L)})\ge\frac1{2L^d}
 \left(\frac{a-(-1)^L\sin(La)/L}{2\pi}\right)^d .
\]
Disk integration of \eqref{eq:cov} for \(d=2,\kappa=1\) gives scaled powers of 0.11856, 0.12847, 0.13431, 0.13570 and 0.13590 as the side length doubles from 4 to 64. For these values each nonzero Fourier coefficient of the disk indicator is \(J_1(|h|)/(2\pi |h|)\), and the zero coefficient is \(1/(4\pi)\). The resulting finite sum is a numerical illustration, not a proof of a limit or an estimate of the optimal minimax constant.

\section{Local convergence without global repair}\label{sec:repair}
Let \(Y\) be a stationary sign field. A spectral gap means that \(\mu_Y(U)=0\) for some nonempty open \(U\subset\T^d\). It need not be the ball used in the leakage estimate. For two stationary sign laws, \(\bar d\) is the infimum of the probability of a mismatch at the origin over all stationarily joined copies. The independent joining is one candidate, but the definition permits all correlations compatible with stationarity.

\begin{theorem}\label{th:repair}
For every finite \(L\), and every stationary sign law \(Y\) with a spectral gap,
\[
 \bar d(X^{(L)},Y)=\tfrac12.
\]
In contrast, on a fixed finite connected nearest-neighbor set \(F\), the total variation distance between \(X^{(L)}|_F\) and the equally weighted two checkerboard phases is at most \((|F|-1)/(L+1)\).
\end{theorem}
\begin{proof}
The coordinate spectral measure of \(X^{(L)}\) is absolutely continuous, by its finite covariance support and zero mean. By Lemma~\ref{lm:shifted} in the appendix, the coordinate spectral measure \(\nu_Y\) is supported on a Haar-null set \(S\). In the unitary shift representation of any stationary joining, the two coordinate functions \(f=x_0,g=y_0\) retain their marginal scalar spectral measures. For the spectral projection \(E(S)\), \(E(S)f=0\) and \(E(S)g=g\), hence \(\E[fg]=0\). For signs, the mismatch probability is \((1-\E[fg])/2=1/2\). This uses only the two coordinate functions; it does not require independence of the joined systems.

For the local comparison, choose the phase of the checkerboard to agree at one site of \(F\); this is a fair phase. Failure of this coupling to agree throughout \(F\) requires equal signs across an edge of a fixed spanning tree. Each such edge has probability \(1/(L+1)\), proving the bound.
\end{proof}

The two-site case makes the difference tangible (Figure~\ref{fig:local}). On an adjacent pair the law is symmetric under a global reversal of signs. It puts total mass \(1/(L+1)\) on equal pairs, while the fair checkerboard puts none there and gives the two opposite pairs equal weight. The two-site total variation distance therefore equals \(1/(L+1)\).
\begin{figure}[htbp]
\centering
\includegraphics[width=.82\linewidth]{figures/local-global.pdf}
\caption{A fixed edge can approach an exact checkerboard in total variation (circles) while the stationary Hamming distance to every gapped sign law stays at one half (squares). The horizontal axis is logarithmic (base two); the two markers coincide at \(L=1\). The upper series is a theorem about stationary joinings, not a finite-sample fit.}
\label{fig:local}
\end{figure}

There is also a distinction between optimal stationary repair and fitting a single observed patch. Fix a nonzero finite polynomial \(R\) whose set \(Y_R\) of global sign solutions of \(R(T)y=0\) is nonempty. With \(Q_N=\{0,\ldots,N-1\}^d\), for each fixed \(L,R\), almost surely
\begin{equation}\label{eq:uniform}
 \sup_{y\in Y_R}\left|\,|Q_N|^{-1}
       \#\{v\in Q_N:X_v^{(L)}\ne y_v\}-\tfrac12\right|
 \ \longrightarrow\ 0 .
\end{equation}
To see this, translate \(R\) to its extreme pivot as in Lemma~\ref{lm:boundary} and let \(r\) bound the translated shifts. Specifying the \(b(N)=N^d-(N-2r)_+^d\) sites of the inner boundary layer fixes all interior values by the height sweep. Thus at most \(2^{b(N)}\) patches occur. For a fixed target patch \(y\) let \(S_y=\sum_{v\in Q_N}X_v^{(L)}y_v\). Within each coordinate residue class modulo \(L\) these products are independent fair signs, because their windows are disjoint. Applying H\"older's inequality across the \(k=L^d\) residue classes and \(\cosh u\le e^{u^2/2}\) within them yields
\(\E e^{tS_y}\le e^{k t^2N^d/2}\).
For every fixed \(\delta>0\), a two-sided Chernoff bound and union bound give
\[
 \Prob\big\{\sup_{y\in Y_R}|S_y|\ge\delta N^d\big\}
 \le 2\exp\big(b(N)\log2-\delta^2N^d/(2L^d)\big).
\]
This is summable in \(N\) since \(b(N)=O_R(N^{d-1})\). Taking a countable sequence \(\delta\downarrow0\) proves \eqref{eq:uniform}. A common recurrence is available for a prescribed hole by Lemma~\ref{lm:defect} or Lemma~\ref{lm:shifted}. This recurrence is fixed independently of the sampled realization. Its equations define a closed shift-invariant set and hold on the support of each exact-gap law. Fixing the hole matters for \eqref{eq:uniform}: every finite observed patch has a periodic extension, and a uniform random translate of that extension has finite spectrum. One cannot take the finite-window supremum over all possible holes.

\section{The pattern entropy carried by a leak}
Let \(h(X)=\lim_{N\to\infty}N^{-d}H(X|_{Q_N})\) be the Shannon entropy rate in nats (the limit exists for stationary finite-alphabet lattice fields by block subadditivity). For a fixed finite integer alphabet \(\mathcal A\), Lemma~\ref{lm:defect} implies
\begin{equation}\label{eq:entropy}
 h(X)=O_{\mathcal A,\kappa,d}\big(\epsilon\log(1/\epsilon)\big)
 \qquad (\epsilon=\epsilon(X)\downarrow0).
\end{equation}
Indeed, put \(D_v=(R(T)X)_v\) and fix the shifted pivot as above. Given the boundary layer of \(X\) and the actual residuals for the interior pivot sites, the height sweep reconstructs \(X|_{Q_N}\). There are \(O_R(N^{d-1})\) boundary sites. By subadditivity,
\(H(X|_{Q_N})\le O_R(N^{d-1})\log|\mathcal A|+N^dH(D_0)\).
The residual alphabet has fixed finite size at most \(b\), counting zero. For \(b\ge2\),
\[
 H(D_0)\le \hb(p_R)+p_R\log(b-1),\qquad p_R\le K\epsilon ,
\]
where \(\hb(p)=-p\log p-(1-p)\log(1-p)\). If the residual is always zero the rate is zero. Otherwise the right side is increasing for all sufficiently small \(p_R\); this proves \eqref{eq:entropy}. It is a bound on Shannon entropy of patterns, not entropy of the Fourier density.

For sharpness in order, take \(d=2\), a fair global sign \(S\), and iid Bernoulli\((p)\) defects \(D_v\) independent of \(S\). Set
\[
 Z_v=S(-1)^{v_1+v_2}+D_v .
\]
The four possible symbols are \(-1,0,1,2\). Each symbol determines its defect bit. Conversely all observed symbols are specified by those bits and the single phase, so \(h(Z)=\hb(p)\). Its centered spectrum is the unit checkerboard atom plus \(p(1-p)m_2\); variance is at least one. If \(\theta_\kappa=m_2(B_\kappa)=\kappa^2/(4\pi)\), then
\[
 \epsilon(Z)=\theta_\kappa p(1-p),\qquad
 h(Z)\sim \theta_\kappa^{-1}\epsilon(Z)\log(1/\epsilon(Z))
 \quad (p\downarrow0).
\]
The extra global phase prevents this example from being finitely dependent. This example gives neither an optimal constant for all fields nor sharpness of the entropy bound for balanced two-valued fields.

\section{Nonzero remote dependence at every distance}\label{sec:leaves}
The volume exponent also occurs when a hard cutoff is replaced by an explicitly two-sided mixing envelope. Define \(\alpha(r)\) as the supremum of
\(|\Prob(A\cap B)-\Prob(A)\Prob(B)|\), for \(A\) measurable at \(X_0\) and \(B\) measurable with respect to any finite collection of sites at \(\ell^\infty\)-distance at least \(r\) from zero. This is a \emph{one-site versus remote-field} coefficient. Finite cylinder events approximate events in the full remote sigma field in probability, so allowing the whole exterior gives the same value. It is not a supremum over two arbitrary separated regions. For \(\ell\ge1\), let \(\mathcal M_\ell\) consist of stationary balanced signs satisfying for every integer \(r\ge1\)
\[
 \tfrac18e^{-r/\ell}\le\alpha(r)\le
     \min\{\tfrac14,(d/2)e^{-r/\ell}\}.
\]
The lower envelope excludes all finitely dependent fields.

\begin{theorem}\label{th:mix}
The class \(\mathcal M_\ell\) is nonempty and
\(\inf_{X\in\mathcal M_\ell}\epsilon(X)\asymp_{d,\kappa}\ell^{-d}\).
\end{theorem}
\begin{proof}
For a balanced sign and a remote sign predictor \(G\), its probability of success is
\(\tfrac12+2[\Prob(X_0{=}1,G{=}1)-\tfrac12\Prob(G=1)]\le\tfrac12+2\alpha(r)\).
A real predictor can be turned into a sign predictor without decreasing its success probability. Apply the sweep from Lemma~\ref{lm:boundary} to a box of side \(2r-1\) and use Lemma~\ref{lm:defect}. This proves
\[
 \epsilon(X)\ge\frac{[1-4\alpha(r)]_+}{2K(2r-1)^d}.
\]
Taking \(r=\lceil\ell\log(4d)\rceil\) bounds \(\alpha(r)\) by \(1/8\) and gives the lower estimate.

For the other direction write \(\rho=e^{-1/\ell}\). At each \(z\in\Z^d\) let arrivals in time form an independent stationary Poisson process of rate \((1-\rho)^d\). An arrival carries a fresh fair sign and a rectangle with lower corner \(z\), independently marked with lengths \(N_j\) having \(\Prob(N_j=s)=(1-\rho)\rho^{s-1},\ s\ge1\). At each site \(n\) take the most recent covering arrival before time zero and multiply its sign by \((-1)^{\sum(n_j-z_j)}\). Call this field \(X_\rho\). The total arrival rate covering a fixed site is one, so the last cover exists uniquely at all sites almost surely. This is a parity-marked lattice specialization of the dead-leaves model \cite{leaves,gommes}, not a new tessellation mechanism.

For a geometric length, \(\E(N_j-s)_+/\E N_j=\rho^s\). The rate covering both 0 and \(h\) is thus \(a=\rho^{\|h\|_1}\), and the rate covering either is \(2-a\). The most recent arrival in the union supplies both signs with probability \(a/(2-a)\). The covariance is therefore \((-1)^{\sum h_j}a/(2-a)\). In particular one remote sign at \(r e_1\) gives \(\alpha(r)\ge \rho^r/[4(2-\rho^r)]\ge\rho^r/8\). For the joint remote upper bound, condition on the uncolored geometry. The left and right extents \(A,B\) of the leaf covering the origin in a single coordinate have law \(\Prob(A=u,B=v)=(1-\rho)^2\rho^{u+v}\): each covering position has rate proportional to the probability that its length is \(u+v+1\), normalized by \(\E N_j\). The coordinate pairs factor independently. These extents describe the whole supplying rectangle, not just its still visible portion. The probability that some extent is at least \(r\) is \(1-(1-\rho^r)^{2d}\). Off this event the origin mark does not appear anywhere in the remote data, so conditional covariance of origin and remote event indicators is zero. On the event it is at most \(1/4\) in absolute value. The balanced origin sign has a geometry-independent conditional marginal, preventing any additional covariance of conditional means. Hence
\(\alpha(r)\le[1-(1-\rho^r)^{2d}]/4\le\min\{1/4,d\rho^r/2\}\).

Finally the covariance is absolutely summable. Expanding \(a/(2-a)\) and using the geometric Fourier series gives a positive density
\[
 \sum_{m\ge1}2^{-m}\prod_{j=1}^d
       \frac{1-\rho^{2m}}{1+2\rho^m\cos q_j+\rho^{2m}}.
\]
For \(|q_j|\le\kappa\) the denominator, written as
\((1-\rho^m)^2+4\rho^m\cos^2(q_j/2)\), is at least
\((1+\rho^m)^2\cos^2(\kappa/2)\). Each factor is then bounded by \(\cos^{-2}(\kappa/2)\tanh(m/(2\ell))\le\cos^{-2}(\kappa/2)m/(2\ell)\). Integration and summation give the asserted \(O_{d,\kappa}(\ell^{-d})\) upper estimate. This proves the theorem for the displayed envelope, not for every possible definition or prescribed profile of mixing.
\end{proof}

For this family the rescaled leakage has a limit. At fixed \(q\in B_\kappa\),
\(\ell(1-\rho^{2m})/(1+2\rho^m\cos q_j+\rho^{2m})\to m/(1+\cos q_j)\).
The bound just proved and \(\sum 2^{-m}m^d<\infty\) permit dominated convergence, giving
\[
 \lim_{\ell\to\infty}\ell^d\epsilon(X_\rho)
 =M_d\int_{B_\kappa}\prod_{j=1}^d(1+\cos q_j)^{-1}\dd m_d(q).
\]
Figure~\ref{fig:disk} compares the finite-window values from Section~\ref{sec:block} (A) with the geometric family at \(d=2,\ \kappa=1\) (B). Only in B is a limit proved. It is a coefficient for one family, not the optimal constant over \(\mathcal M_\ell\).

\begin{figure}[htbp]
\centering
\includegraphics[width=.94\linewidth]{figures/rescaled-disk.pdf}
\caption{Power in the radius-one disk in two dimensions, multiplied by \(L^2\) for the finite windows (A) and by \(\ell^2\) for the infinite-range geometric leaves (B). Each horizontal step doubles the length. Points use the finite Fourier sum and the integrated positive density, respectively. The dashed line in B evaluates that family's limiting integral (approximately \(0.1360053\)). No limit is inferred for A, and neither panel identifies the best constant among all admissible fields.}
\label{fig:disk}
\end{figure}

\paragraph{How well does a finite version approximate this field?}
Retain the arrivals and marks of \(X_\rho\), but delete all rectangles with any side longer than \(s\), and call the field of last retained marks \(X_{\rho,s}\). Its input anchor boxes for sets at distance at least \(s\) are disjoint, so it is \(s\)-dependent. Each site has a positive rate of retained covers. At one covered site a side length is size-biased, giving the exact tail
\[
 t_s=\frac{\sum_{k>s}k(1-\rho)\rho^{k-1}}{\E N_j}
       =\rho^s[1+s(1-\rho)],\qquad p_s^*=1-(1-t_s)^d .
\]
The full winner is discarded with probability \(p_s^*\). When this happens the two winners have distinct, conditionally independent fair marks. Thus this particular stationary coupling has one-site mismatch exactly \(p_s^*/2\), an \emph{upper bound} on the optimal distance. Yet \(X_\rho\) itself has an absolutely continuous coordinate spectrum, so the projection argument of Theorem~\ref{th:repair} gives distance exactly \(1/2\) to each gapped sign law.

For a fixed \(\rho\) and a fixed nonempty solution class \(Y_R\) as in \eqref{eq:uniform}, the same almost-sure patch conclusion holds for \(X_\rho\). A union bound over sites and the finite-range exponential estimate show that the chance that some target patch has absolute average sign product at least \(\delta>0\) is at most
\[
 N^d p_s^*/2+2\exp\{b(N)\log2-\delta^2N^d/(2s^d)\}.
\]
Choose \(s=\lceil(d+3)\ell\log N\rceil\) for \(N\ge2\). The first term is \(O_{d,\ell}(N^{-3}(1+\log N))\); in the second, the volume divided by \((\log N)^d\) dominates the boundary \(O_R(N^{d-1})\). Both terms are summable, and Borel--Cantelli yields the result for a countable sequence \(\delta\downarrow0\). A target may be chosen after seeing the patch only \emph{within the fixed recurrence class}.

\appendix
\section{The small integer multiplier}\label{app:bridge}
We need an exterior small-polynomial estimate, not merely a polynomial known to annihilate exactly gapped fields. Here we give the fixed-box argument in its dimension-independent form, explaining which part is shared with the two-dimensional exact-hole argument in \cite[Appendix A]{comp}.

\begin{lemma}\label{lm:small}
Fix a nonempty open box \(B=(-a,a)^d\subset\T^d\) with \(a<\pi/2\). For each \(\delta>0\) some nonzero polynomial with integer coefficients has supremum \(<\delta\) on \(\T^d\setminus B\).
\end{lemma}
\begin{proof}
Use the one-variable concentration estimate proved in \cite[Appendix A.1]{comp}: for a fixed symmetric arc \(I=(-a,a)\), along unbounded degrees \(n\), the restriction Gram matrix \(A_n\) of \(1,z,\ldots,z^n\) on \(I\) has at least \(\gamma(n+1)\) eigenvalues in \([1-e^{-cn},1]\). Its entries are real, and Haar measure is normalized on the whole circle. That estimate, not the earlier two-dimensional integer filter, is what tensors. Indeed, in the product monomial basis on \(\T^d\), the exterior Gram matrix is \(G=I_{D}-A_n^{\otimes d}\), \(D=(n+1)^d\). At least \(\gamma^dD\) eigenvalues of \(G\) are at most \(1-(1-e^{-cn})^d\le de^{-cn}\); the rest are at most one. It is positive definite since a polynomial vanishing on the exterior open set is zero. Hence \(\log\det G\le -c_d nD\) for large \(n\).
The ellipsoid \(u^{\mathsf T}Gu<t^2\) has volume \(\mathrm{vol}(B_1^D)t^D/\sqrt{\det G}\) in the \emph{real} coefficient space. Minkowski's theorem and \(\mathrm{vol}(B_1^D)^{-1/D}=O(\sqrt D)\) yield a nonzero integer vector with exterior \(L^2\) norm \(O(\sqrt D\,e^{-c'_d n})\). This is an instance of integer-polynomial approximation; see \cite{cheb} for the general multivariate problem.

To pass to the supremum, cover the exterior by the \(d\) closed product strips with at least one coordinate outside \(I\). On each fixed proper arc, the derivative of a degree-\(n\) polynomial is bounded in modulus by \(C(n+1)^2\) times its arc supremum \cite[Lemma 2]{bsw}; the same bound holds on a full circle. Holding the other coordinates fixed gives this derivative bound with the strip supremum in each coordinate. At a strip maximum there is a one-sided product of arc intervals of lengths \(c_d(n+1)^{-2}\) throughout which the modulus remains at least half its maximum. Thus each strip supremum costs at most \(C_d(n+1)^d\) times the exterior \(L^2\) norm, and the exponential gain remains. The same norm comparison works for any fixed positive-length product of arcs.
\end{proof}

For the use in Lemma~\ref{lm:defect}, take a closed box inside \(B_\kappa\) and apply Lemma~\ref{lm:small} to a smaller open box. Multiplication of its polynomial by \(z_1-1\) kills the mean atom at an exterior-norm cost of at most two. This gives the required \(H\). Existence, not reasonable numerical size for this filter, is all that the predictor argument uses.

\begin{lemma}\label{lm:shifted}
For any nonempty open \(U\subset\T^d\), a nonzero integer polynomial depending only on \(U,d\) annihilates every bounded integer-valued real stationary field whose covariance measure vanishes on \(U\). In particular \(\nu_X\) is singular relative to \(m_d\).
\end{lemma}
\begin{proof}
Real covariance is inversion symmetric. Choose a small box \(B=c+(-a,a)^d\) with closure inside \(U\) and disjoint from the closure of \(-B\), leaving an open subset outside their union; the fixed points of inversion are finite. On \(K=\T^d\setminus(B\cup -B)\) the Gram matrix on the box of monomials is real, positive definite and at most the complement Gram matrix for \(B\) alone. Translation of one frequency box acts by diagonal unitary conjugation, preserving the eigenvalue bounds above. Min--max then gives \(\log\det G_K\le-c'nD\), and the real Minkowski argument applies. Partition the complement by all interval endpoints of the two boxes. It is covered by closures of finitely many positive-volume products of arcs, so the same polynomial norm conversion applies. Obtain \(P\ne0\) with \(\sup_K |P|<1/4\), and put \(H=(z_1-1)P\). On \(K\cup\{0\}\) (frequency notation) \(|H|<1/2\). A smooth cutoff \(\chi\), equal to one there and supported where \(|H|<\rho<1\), gives \(\|\chi H^j\|_W\to0\) by the derivative estimate in Lemma~\ref{lm:defect}. Since \(\nu_X\) is supported on \(K\cup\{0\}\), spectral isometry identifies \(H^j(T)X\) with \((\chi H^j)(T)X\). For large fixed \(j\), the latter has samplewise modulus less than one while the former is integer valued. It vanishes almost surely. The spectral identity implies \(H=0\) almost everywhere for \(\nu_X\), so \(H(T)X\) vanishes at all sites almost surely by stationarity and countability. Finally a nonzero Laurent polynomial has a Haar-null torus zero set: expand in one variable, exclude the null set where all coefficients vanish by induction, and apply the finite-root bound on the remaining one-dimensional fibers.
\end{proof}

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}